\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Splitting Latin squares and Steiner triple systems into plexes of prescribed sizes},pdfauthor={Emma Vine},
  pdfsubject={Latin squares and combinatorial designs},
  pdfkeywords={Latin square, plex, Steiner triple system, orthogonal partition, asymptotic enumeration}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{section}{Section}{Sections}
\Crefname{section}{Section}{Sections}
\crefname{equation}{}{}
\Crefname{equation}{}{}

\DeclareMathOperator{\Ent}{Ent}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\bOne}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\cS}{\mathcal S}
\newcommand{\cW}{\mathcal W}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\newcommand{\cA}{\mathcal A}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\hj}{\widehat\jmath}
\newcommand{\cU}{\mathcal U}

\newcommand{\leanabstract}{The existence and counting statements have been verified in Lean~4.}

\newcommand{\leansection}{%
\section*{Formal verification}
We used Lean 4.36.0 and Mathlib v4.36.0. All names below are in the namespace \texttt{Splitting}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Declaration & Scope \\
\midrule
\Cref{thm:main} & \texttt{ordered\_splittings\_all} & Both structures, existence and number \\
\Cref{cor:quarters} & \texttt{four\_quarters\_all} & With the definition of a partition \\
\Cref{cor:quarters} & \texttt{four\_quarters\_explicit} & With rows, columns and symbols \\
Square of order $8$ & \texttt{cyclic\_eight} & The colouring in the introduction \\
\bottomrule
\end{tabular}
\end{center}
The formal definitions require bijections in each row and column of a square, and exactly one triple per pair of distinct points in a
Steiner triple system. Ordered partitions are colourings of the cells, and the parts are labelled even if their sizes are equal. For each
$\eps>0$ the formal theorem gives one threshold $n_0(\alpha,m,\eps)$ for all objects and all $k_1,\dots,k_m$, beyond which a partition exists and the
number of partitions lies between $\exp((H-\eps)N)$ and $\exp((H+\eps)N)$. The rate in \cref{sec:questions} has not been
formalized for \cref{thm:main}. The proofs use only the standard axioms of Lean.

\emph{What is reused.} The definitions, the selection of $X$ and $G$ (\cref{thm:selection}) and the arithmetic behind \cref{lem:divisible} are
imported from the formalization of~\cite{V}. The analysis behind \cref{thm:analysis} was formalized there for probabilities with
a large part. Its modules that do not depend on the definition of these probabilities are imported. The other $117$ were
adapted after condition \eqref{eq:largepart} had been removed from the
hypotheses. Apart from names, $106$ of them are unchanged, $7$ differ in at most three lines, and $4$ short modules that pass
the hypotheses on were rewritten. The formal version of \cref{lem:eighteen} was adapted in the same way from the part of~\cite{V} on
Steiner triple systems of order divisible by $3$, without the hypothesis on the order. The adapted modules confirm the corresponding claim for the formal
analysis, namely that it does not use the condition.

\emph{Differences between the two proofs.} The formal proof has the same main steps, namely the balanced weight, the separation argument, the
inequality for one integral relation, and the three cases of \cref{sec:steiner,sec:often,sec:crossings}. It differs from the text in the following points.
\begin{itemize}
\item The logarithm is replaced by an integer parameter $r$ with $r^{1000}\le n$, and the exponents are different.
\item We scale relations up before rounding, so that $Y\ge n$ in \cref{prop:one}. The formal proof does not use this. It proves the
inequality for every $b$ and treats small $Y$ separately, by rounding $b$ to integers.
\item In \cref{sec:proofmain} the correction of the phases uses \cref{lem:transfer}, which rests on H{\aa}stad's theorem. The formal
proof uses a finite Fourier argument on a grid instead. H{\aa}stad's theorem is not formalized. The analysis is also carried out on a finite grid, as explained in~\cite{V}.
\item In \cref{sec:often} the formal proof takes the subgroup for one type from a theorem on sets of small doubling in Mathlib, and derives the
statement for the other types from it.
\item In \cref{sec:crossings} the formal proof does not list the crossings. It uses a closed formula for their signed number.
\end{itemize}
}

\begin{document}
\title[Splitting Latin squares and Steiner triple systems]%
{Splitting Latin squares and Steiner triple systems\\into plexes of prescribed sizes}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{January 1, 2027}
\begin{abstract}
Into which plexes can every large Latin square be split? A $k$-plex
meets each row, column and symbol exactly $k$ times. Fix $m\ge2$ and
$\alpha>0$, and let $k_1,\dots,k_m\ge\alpha n$ be integers with sum $n$,
all even if $n$ is even. We prove that every Latin square of
sufficiently large order $n$ can be partitioned into a $k_1$-plex,
\dots, and a $k_m$-plex. For example, every large Latin
square of order divisible by $8$ splits into four $\frac n4$-plexes. An
earlier theorem required one part to exceed a third of the
square, and we remove this condition. The same holds for Steiner
triple systems under the necessary divisibility condition. In both cases
the number of ordered partitions is $\exp((H+o(1))N)$, where $N$ is the
number of cells or blocks and $H$ is the entropy of the proportions.
The new ingredient is a weight on the cells that
vanishes where the earlier probabilities were too large. Its
existence reduces by convex duality to an inequality for one integral
relation at a time. \leanabstract
\end{abstract}
\maketitle
\section{Introduction}

\subsection{The question and the result}

A \emph{Latin square} of order $n$ is an $n\times n$ array filled with
$n$ symbols so that each symbol occurs once in each row and once in each
column. A \emph{$k$-plex} is a set of cells that meets each row, each
column and each symbol exactly $k$ times. If the cells of a square are
partitioned into a $k_1$-plex, a $k_2$-plex, \dots, and a $k_m$-plex,
then $k_1+\dots+k_m=n$. Which lists $k_1,\dots,k_m$ occur in every square?

There is one well-known obstruction. If $n$ is even, the addition table of $\Z_n$ has
no $k$-plex with $k$ odd, see Wanless~\cite[Theorem~7]{Wanless}. So for
even $n$ all the $k_i$ have to be even. We show that for parts of
positive proportion and large $n$ there is no other restriction. Here is the
simplest new case.

\begin{corollary}\label[corollary]{cor:quarters}
Every Latin square of sufficiently large order $n$ divisible by $8$ can
be partitioned into four $\frac n4$-plexes. In other words, its cells can be
coloured with four colours so that each colour occurs exactly $\frac n4$ times in
each row, in each column and on each symbol.
\end{corollary}

For example, this is such a colouring of the addition table of
$\Z_8$. The entry in row $x$ and column $y$ is the symbol $x+y$, and its
colour $a$, $b$, $c$ or $d$ is written as an index.
\[
\setlength{\arraycolsep}{5pt}
\begin{array}{cccccccc}
0_d&1_a&2_b&3_c&4_a&5_c&6_d&7_b\\
1_b&2_d&3_a&4_a&5_c&6_c&7_d&0_b\\
2_a&3_c&4_b&5_b&6_d&7_d&0_a&1_c\\
3_a&4_d&5_d&6_b&7_a&0_b&1_c&2_c\\
4_c&5_b&6_c&7_a&0_d&1_a&2_b&3_d\\
5_d&6_a&7_c&0_c&1_b&2_a&3_b&4_d\\
6_b&7_b&0_a&1_d&2_c&3_d&4_c&5_a\\
7_c&0_c&1_d&2_d&3_b&4_b&5_a&6_a
\end{array}
\]

A \emph{Steiner triple system} of order $n$ is a set of $n$ points with
a family of $3$-element subsets, called blocks, such that any two points
lie in exactly one block. Each point lies in $(n-1)/2$ blocks. A
\emph{$k$-plex} of the system is a set of blocks that contains each point
exactly $k$ times, also called a $k$-parallel class. It has $kn/3$
blocks, so $3\mid kn$.

We treat both structures together. Write $\rho=n$ for a Latin square of
order $n$ and $\rho=\frac{n-1}2$ for a Steiner triple system of order
$n$. An integer $k$ is \emph{admissible} if one of the following holds.
\begin{itemize}
\item We consider Latin squares of odd order.
\item We consider Latin squares of even order, and $k$ is even.
\item We consider Steiner triple systems of order $n$, and $3\mid kn$.
\end{itemize}
For positive numbers $x_1,\dots,x_m$ with sum $1$ let
$\Ent(x_1,\dots,x_m)=-\sum_ix_i\log x_i$.

\begin{theorem}\label[theorem]{thm:main}
For every $\alpha>0$ and $m\ge2$ there is $n_0(\alpha,m)$ such that the
following holds for every Latin square and every Steiner triple system of order
$n\ge n_0(\alpha,m)$. Let $k_1,\dots,k_m\ge\alpha\rho$ be admissible
integers with $k_1+\dots+k_m=\rho$. Then the cells (or blocks) can be
partitioned into a $k_1$-plex, a $k_2$-plex, \dots, and a $k_m$-plex. The number of
such ordered partitions is
\[
 \exp\Big(\Big(\Ent\Big(\frac{k_1}\rho,\dots,\frac{k_m}\rho\Big)+o(1)\Big)N\Big),
\]
where $N$ is the number of cells or blocks, and the $o(1)$ tends to $0$ as
$n\to\infty$, uniformly in the square or system and in $k_1,\dots,k_m$,
for fixed $\alpha$ and $m$.
\end{theorem}

\Cref{cor:quarters} is the case $m=4$, $\alpha=\frac14$ for
Latin squares. For Steiner triple systems of order $n=18t+1$ we have
$\rho=9t$, and the theorem gives a partition into three $3t$-plexes when $t$ is large.

In the earlier paper~\cite[Theorem~1.3]{V} we proved \cref{thm:main}
under the additional condition
\begin{equation}\label{eq:largepart}
 \max_ik_i\ge\Big(\frac13+\alpha\Big)\rho .
\end{equation}
We asked there~\cite[Section~8, Question~2]{V} whether this condition is necessary, and
mentioned four equal parts as an example. The answer is that it is not. The
condition \eqref{eq:largepart} always holds for $m=2$ once $\alpha\le\frac16$, which we may assume, so the
existence of single plexes is not new here.

\subsection{What was known}

\emph{Typical squares and systems.} Bowtell and
Montgomery~\cite[Theorem~1.1]{BM} proved that almost every Latin square
can be partitioned into $n$ transversals, that is, $1$-plexes. Grouping the transversals gives
partitions with all lists $k_1,\dots,k_m$. Hou and
Zhang~\cite{HZ} counted these decompositions and proved
the analogue for almost all Steiner triple systems of order
$n\equiv3\pmod6$. \Cref{thm:main} concerns \emph{every} large
square and system. Some of them have no transversal, or no parallel class:
for Latin squares take the addition table of $\Z_n$ with $n$ even, and for Steiner triple
systems of infinitely many orders $n\equiv3\pmod 6$ see Bryant and Horsley~\cite{BH}.

\emph{Duplexes.} Rodney's conjecture asks for a $2$-plex, or duplex, in
every Latin square of order at least two.
Wanless~\cite[Conjectures~2 and~3]{Wanless} formulated the stronger
conjecture that every Latin square of order $n$ has $\lfloor\frac n2\rfloor$ disjoint
duplexes, and verified it up to order $8$. Egan and
Wanless~\cite[Theorem~4.3]{EWpart} reached order $9$. See
\cite[Conjectures~1.1 and~1.2]{EWpart} for the attribution to Rodney. This
conjecture would give the existence part of \cref{thm:main} for Latin squares of even order by taking
unions. Cavenagh and Wanless~\cite{CW} study which Cayley tables of
abelian groups can be partitioned into symmetric duplexes, and relate such
partitions to balanced tournament designs.

\emph{Partitions into plexes.} Egan and Wanless~\cite{EWpart} study
partitions of Latin squares into plexes that contain no smaller plexes.
Pula~\cite[Section~3]{Pula} asked whether every Latin square of order
$n>2$ can be partitioned into proper plexes. For
large orders this was answered in~\cite{V}. Egan and
Wanless~\cite{EW} constructed for every even $n>2$ a Latin square with no
$k$-plex for any odd $k<\lfloor\frac n4\rfloor$.

\emph{Approximate degrees.} Alon, Haxell, Milojevi\'c and
Verstra\"ete~\cite[Theorem~1.3]{AHMV} proved that a $\rho$-regular
$3$-uniform hypergraph has, for each $1\le k\le\rho$, a spanning
subhypergraph with all degrees in $\{k,k+1,k+2\}$. This covers all
Latin squares and Steiner triple systems, but the degrees need not be equal.

We have found no earlier result on partitions of every large Latin square into
plexes of prescribed sizes without condition \eqref{eq:largepart}.

\subsection{Idea of the proof}\label{sec:idea}

We recall the method of~\cite{V}. A \emph{letter} is a row, a column or a symbol, or a point of the
Steiner triple system. Give each cell $e$ a random colour $i\in\{1,\dots,m\}$
with probability $p^i_e$, independently. The
probabilities are chosen so that each letter expects $k_i$ cells of colour $i$. One
has to show that all these numbers are correct with positive probability.
This probability is an integral over phases $\theta=(\theta_v)$, one
for each colour $i<m$ and each letter. The integrand is small unless nearly all sums
$\theta_e=\sum_{v\in e}\theta_v$ are close to multiples of $2\pi$. There can
be several regions of this kind, and in each of them the contribution must have
the right sign. This happens if $p^i$ takes the same values as an
integral weight on a certain list of relations. A \emph{relation} here is a vector
$(\delta_e)$ of small real numbers $\delta_e\equiv\theta_e\pmod{2\pi}$.

\emph{Where the third comes from.} Pula's weight $\Phi_f$ is an
integral function on the cells with equal sums at all letters. It
equals $3-n$ at the cell $f$ of a Latin square, $1$ at the cells that share one letter with $f$, and $0$
elsewhere. The sum at each letter is $2$. In~\cite{V} one takes
$p^i=\frac{k_i}nM$ plus small corrections, where $M$ is $\frac n2$ times the average of $\Phi_f$
over a set $G$ of good cells. The set $G$ contains almost all
cells, and $M$ is close to $1$ on it. But a cell outside $G$
can lie in no $\Phi_f$ with the negative coefficient $3-n$, and then $M$ is
close to $\frac32$ there. So on such a cell the colours $i<m$ need the
total probability $\frac32\sum_{i<m}\frac{k_i}n$. This is at most $1$
only if $k_m\ge\frac n3$. This is the source of \eqref{eq:largepart}.

\emph{How it disappears.} We replace $M$ by a weight $Q$ with values in
$[0,1+\zeta]$, where $\zeta\to0$, which is close to $1$ on $G$ and may be as small as $0$ on
the cells outside $G$. We need $Q$ to have the same
letter sums as $M$ and the same value as $M$ on every short relation.
Then
\[
 \frac{k_i}n\big((1-\alpha)Q+\alpha M\big)+\text{small corrections}
\]
works for each colour $i<m$. It is bounded below by a positive constant where it
has to be, because of the term $\alpha M$, and its sum over $i<m$ is at most
$(1-\alpha)(1+\frac\alpha2)+o(1)<1$.

\emph{Why $Q$ exists.} By separation of convex sets, $Q$ exists unless one linear
combination of short relations violates a certain inequality. We scale and round this combination,
and obtain a single integral relation that violates it. Such a relation is described by integers $j_e$, one for
each cell, which vanish on $G$ and have the same sum $J$ at each letter. One
must show that
\begin{equation}\label{eq:introineq}
 \frac{3n}2J\le\sum_{e}j_e^+ +\text{error},
\end{equation}
together with a version in which an arbitrary function $\sum_{v\in e}b_v$ is subtracted. This is
not obvious. Since $\sum_ej_e=nJ$, the inequality says that if $J>0$ there
must also be negative $j_e$, of total size about $\frac n2J$. In a
Latin square the letters have labels $\psi_v\in\Z_n$ such that the
sum of the three labels of $e$ is $j_e$ modulo $n$. We distinguish two cases.

If some label is repeated often, then almost all labels lie in a proper
coset structure, and $j_e$ is itself of the form $\sum_{v\in e}r_v$ except on a few
cells. Then the inequality is easy. This is also what happens in every
Steiner triple system.

If no label is repeated often, think of $j_e$ as a motion of a label by
$|j_e|$ unit steps around the cycle $\Z_n$. Each step crosses one of the $n$ cuts
between consecutive elements. For a fixed letter $x$ we count the signed crossings
of each cut by the cells containing $x$. The key fact is that this number is
\emph{exactly zero}, for most letters $x$, unless the cut is one of a small number of
exceptional cuts. So we can discard all steps across ordinary cuts
without changing the sums. What remains are the crossings of
exceptional cuts. Counting them in the three coordinates gives
\eqref{eq:introineq} with the factor $\frac32$.

\subsection{Limits}
The number $n_0(\alpha,m)$ is not computed. The proportions
$k_i/\rho$ are bounded below by a constant, so the theorem says nothing about
plexes of fixed size. In particular it says nothing about Rodney's
conjecture, or about partitions of a whole square into duplexes or
transversals. For even $n$ we do not say which squares have partitions with
some odd $k_i$.

\subsection{Plan}
\Cref{sec:setup} fixes the notation. \Cref{sec:quoted} states what we
use from~\cite{V} and explains why it does not depend on
\eqref{eq:largepart}. \Cref{sec:prob} states the existence of the weight $Q$
(\cref{prop:balanced}) and deduces \cref{thm:main}. \Cref{sec:duality} reduces
\cref{prop:balanced} to an inequality for a single integral relation (\cref{prop:one}).
\Cref{sec:potentials} proves the easy case of this inequality, \cref{sec:steiner}
treats Steiner triple systems, and \cref{sec:latin} treats Latin squares.

\section{Setting}\label{sec:setup}

We use the notation of~\cite{V}. Let $\cS$ be a Latin square or a
Steiner triple system of order $n$. We have a set $V$ of \emph{letters}
and regard $\cS$ as a set of $3$-element subsets of $V$, called
\emph{cells}.
\begin{itemize}
\item For a Latin square, $V=V_1\cup V_2\cup V_3$, where $V_1$ is the
set of rows, $V_2$ the set of columns and $V_3$ the set of symbols, taken to be
disjoint. A cell is $\{v_1,v_2,v_3\}$, where $v_3$ is the symbol in row $v_1$
and column $v_2$. We call $1,2,3$ the \emph{types}.
\item For a Steiner triple system, $V$ is the set of points and the
cells are the blocks.
\end{itemize}
The \emph{star} of a letter is the set of cells containing it. For a
function on the cells, its \emph{star sums} are its sums over the stars. We use the
following numbers.
\begin{center}
\begin{tabular}{lccccc}
\toprule
&$|V|$&$\rho$&$q$&$w$&$|\cS|$\\
\midrule
Latin square&$3n$&$n$&$n$&$2$&$n^2$\\
Steiner triple system&$n$&$\frac{n-1}2$&$\frac{n-3}2$&$3$&
$\frac{n(n-1)}6$\\
\bottomrule
\end{tabular}
\end{center}
Each star has $\rho$ cells, so $|\cS|=\rho|V|/3$. Two letters lie in at
most one common cell. In a Latin square two letters of different types lie in exactly one
common cell, and in a Steiner triple system any two letters do.

\begin{lemma}[{Pula~\cite[Theorem~3]{Pula}, \cite[Lemma~2.1]{V}}]\label[lemma]{lem:weight}
For cells $e,f$ let $\Phi_f(e)=|e\cap f|$ if $e\ne f$, and
$\Phi_f(f)=3-q$. Then $\Phi_f(e)=\Phi_e(f)$, and all star sums of $\Phi_f$
are equal to $w$. Moreover $\sum_f|\Phi_f(e)|\le4n$ for every
cell $e$, if $n\ge9$.
\end{lemma}
\begin{proof}
If $v\notin f$, then $v$ lies in exactly one common cell with each letter of $f$, except
with the letter of its own type in a Latin square. So the star sum at $v$ is $w$. If
$v\in f$, it is $(\rho-1)+(3-q)=w$. Finally,
$\sum_f|\Phi_f(e)|=3(\rho-1)+(q-3)\le4n$.
\end{proof}

For $b\in\R^V$ and a cell $e$ we write $b_e=\sum_{v\in e}b_v$. We call
the function $e\mapsto b_e$ a \emph{potential}. If $g$ is a function on the cells whose
star sums are all equal to $a$, then
\begin{equation}\label{eq:pair}
 \sum_{e\in\cS}g_eb_e=a\sum_{v\in V}b_v .
\end{equation}
In particular $\sum_eb_e=\rho\sum_vb_v$. A \emph{real gauge} is the zero vector for a Steiner
triple system. For a Latin square it is a vector
$t\in\R^V$ that is constant on each type, with three constants of sum $0$. If
$t$ is a real gauge then $t_e=0$ for all $e$ and $\sum_vt_v=0$.

Let $\T=\R/2\pi\Z$, and for $x\in\T$ let $\norm x$ be the distance from
$x$ to $0$. A \emph{phase} is an element $\theta\in\T^V$. We write
$\theta_e=\sum_{v\in e}\theta_v$. A \emph{gauge} is a phase $\gamma$ of the
following form. For a Latin square, $\gamma$ is constant on each type and the three
constants have sum $0$. For a Steiner triple system $\gamma$ is constant and
$3\gamma=0$. Then $\gamma_e=0$ for all $e$. If $k$ is admissible, then
\begin{equation}\label{eq:gaugesum}
 k\sum_v\gamma_v=0 .
\end{equation}
This is clear for Latin squares. For Steiner triple systems the left side is
$\frac{kn}3\cdot3\gamma$.

For real numbers $\delta=(\delta_e)_{e\in\cS}$ put
$\Psi_f(\delta)=\sum_e\Phi_f(e)\delta_e$. If
$\delta_e\equiv\theta_e\pmod{2\pi}$ for all $e$, then, as
$\Phi_f$ is integral,
\begin{equation}\label{eq:wsum}
 \Psi_f(\delta)\equiv w\sum_v\theta_v\pmod{2\pi}\qquad(f\in\cS).
\end{equation}

For $X\subset V$ let $R(X)$ be the set of cells whose three letters all lie
in $X$. Since two letters determine at most one cell, $|R(X)|\le|X|^2$, each
letter lies in at most $|X|$ cells of $R(X)$, and a letter outside $X$ lies in at
most $|X|$ cells that meet $X$. We call the
cells outside $R(X)$ \emph{active}, and write
\[
 \cA=\cS\setminus R(X),\qquad E_X(\theta)=\sum_{e\in\cA}\norm{\theta_e}^2 .
\]
If a cell $f$ contains no letter of $X$, then $\Phi_f=0$ on $R(X)$.

\emph{Conventions.} Let $\ell=\log n$ and
\begin{equation}\label{eq:parameters}
 T=\ell^4,\qquad\zeta=\ell^{-3},\qquad K_*=\ell^{10},\qquad K=\ell^{61}.
\end{equation}
The letters $C,c>0$ denote constants that may change from line to
line. They depend only on $\alpha$ and $m$. The order $n$ is assumed to
be large in terms of these parameters, and all $O(\cdot)$ and $o(\cdot)$ are uniform in
$\cS$ and in the $k_i$. We write $x^+=\max(x,0)$ and $x^-=\max(-x,0)$. We treat $K$ and the other powers of
$\ell$ as integers, since rounding them changes nothing.

\section{What we use from the earlier paper}\label{sec:quoted}

\subsection{From probabilities to partitions}

The first result contains the whole analytic part of~\cite{V}. It says that suitable
probabilities give partitions.

\begin{theorem}[{\cite[Sections~5--7]{V}}]\label[theorem]{thm:analysis}
Let $m\ge2$ and $c_0,C_0>0$. There are $n_1$ and $C$, depending only on
$m,c_0,C_0$, such that the following holds for $n\ge n_1$. Let $k_1,\dots,k_m$ be positive
admissible integers with sum $\rho$, and $\kappa_i=k_i/\rho$. Let $X\subset V$ and let $G\subset\cS$ be a set of
cells without letters in $X$. Let $p^1,\dots,p^m:\cS\to[0,1]$
be functions with $\sum_ip^i=1$. Assume the following.
\begin{enumerate}
\item[(a)] $|X|\le\ell^{30}$ and $|\cS\setminus G|\le n\ell^{31}$, and
every letter $v\notin X$ lies in at most $\zeta n$ cells that have no
letter in $X$ and are not in $G$.
\item[(b)] If $E_X(\theta)\le T$, then $\norm{\theta_e}\le\ell^{-6}$ for
all active cells $e$.
\item[(c)] All star sums of $p^i$ are equal to $k_i$, for $1\le i\le m$.
\item[(d)] If $e\in R(X)$ then $p^m_e=1$. If $e$ is active, then
$c_0\le p^i_e\le1-c_0$ for $1\le i\le m$. If $e\in G$, then
$|p^i_e-\kappa_i|\le C_0\zeta$ for $1\le i\le m$.
\item[(e)] If $i<m$ and $E_X(\theta)\le T$, and $\delta_e\in(-\pi,\pi]$
represents $\theta_e$, then
\[
 \sum_{e\in\cA}p^i_e\delta_e\equiv k_i\sum_v\theta_v+O(n^{-10})\pmod{2\pi},
\]
where the constant in $O(\cdot)$ is at most $C_0$.
\end{enumerate}
Then the number of ordered partitions of $\cS$ into a $k_1$-plex, \dots, and a
$k_m$-plex is at least
\begin{equation}\label{eq:lower}
 \exp\Big(\Ent(\kappa_1,\dots,\kappa_m)\,|\cS|-\frac{Cn^2}{(\log n)^3}\Big)>0 .
\end{equation}
\end{theorem}

In~\cite{V} this is not stated as a separate theorem. There the $k_i$
satisfy \eqref{eq:largepart}, and the $p^i$ are the functions built in~\cite[Section~4]{V}. We now
explain which lines have to be read differently.

\begin{proof}[Proof, from~\cite{V}]
Put $d=m-1$. Section~5 of~\cite{V} begins with a paragraph that orders the $k_i$
so that $k_m$ is the largest and deduces $\sum_{i<m}\kappa_i\le\frac23-\alpha$
from \eqref{eq:largepart}. This is used twice in that paragraph and nowhere else.
\begin{itemize}
\item It allows one to apply \cite[Proposition~4.1]{V} to
each $k_i$ with $i<m$. This yields $p^1,\dots,p^{m-1}$ with the
properties (a), (b), (c), (e), and with the bounds of (d) for $i<m$.
\item It gives $\sum_{i<m}p^i_e\le\frac32(\frac23-\alpha)+C\zeta\le1-\alpha$
for active $e$. With this the paragraph proves
\cite[display~(5.1)]{V}, that is,
\[
 c\le p^i_e\le1-c\quad(e\in\cA),\qquad p^i_e=\kappa_i+O(\zeta)\quad(e\in G)\qquad(1\le i\le m),
\]
for $p^m=1-\sum_{i<m}p^i$, where $c=c(\alpha,m)>0$.
\end{itemize}
In our theorem all of this is assumed. So this paragraph is replaced by
the hypotheses (a)--(e), with $c=c_0$. We list what the rest of the argument uses.
\begin{itemize}
\item \emph{Section~5 of~\cite{V} after the first paragraph.} The Fourier formula (5.2) uses
only that the cells are coloured independently with probabilities
$p^i_e$. The gauge invariance of its integrand is \eqref{eq:gaugesum}, for
admissible $k_i$. The bounds on the characteristic functions (Lemma~5.1) and on the
quadratic form of the Gaussian model (display~(5.5)) use $p^i_e\ge c$ for active $e$, and that the
cells of $R(X)$ have a fixed colour. Lemma~5.2 does not involve the $p^i$. Lemma~5.3 is about Gaussian
vectors with this quadratic form, and uses only (5.5). Lemma~5.4
uses (a), the estimate $p^i_e=\kappa_i+O(\zeta)$ on $G$ and a lower bound $\kappa_i\ge c$. Here (d), applied to a
cell of $G$, gives $\kappa_i\ge c_0-C_0\zeta\ge c_0/2$ for large $n$.
\item \emph{Section~6 of~\cite{V}.} The classes of phases, the minimisers and all upper bounds use the results of Section~5 and the
bound on $|X|$. Proposition~6.4, on the classes of low energy, uses in addition the bound on $|\cS\setminus G|$ in (a), (b), (c),
(e), the estimate on $G$, and $p^i_e=0$ for $e\in R(X)$ and $i<m$, which follows from (d).
\item \emph{Section~7 of~\cite{V}.} The existence proof combines the results of Section~6
and gives the lower bound $e^{-Cn\ell}$ for the probability $\mathsf P$ that the
random colouring is a partition of the required kind. In such a
colouring all cells of $R(X)$ have colour $m$. By (d) the
logarithm of the probability of one such partition is
$\sum_i|S_i|\log\kappa_i+O(\zeta n^2)+O(n\ell^{31})=-\Ent(\kappa_1,\dots,\kappa_m)|\cS|+O(\zeta n^2)$,
where $S_i$ is the $k_i$-plex. Dividing gives \eqref{eq:lower}.
\end{itemize}
Neither the order of the $k_i$ nor the number $\alpha$ appears in these arguments, except through the
constant $c$.
\end{proof}

For the reader's convenience we recall how the argument runs. By Fourier
inversion, $\mathsf P$ is the integral over $\theta\in(\T^V)^{m-1}$ of
a product over the cells. Outside the region where $E_X(\theta)\le K_0n\ell$ the
integrand is negligible. This region splits into at most $e^{O(\ell^2)}$
classes of phases that are close to each other up to gauges. If the
minimal energy in a class is more than $T$, its contribution is negligible.
If it is at most $T$, then by (c) and (e) the linear terms of the exponent cancel, and the
integral over the class is a positive number times the integral around $\theta=0$, up to a small
error. The latter is computed by a cubic perturbation of a Gaussian integral, and
its real part is positive.

\subsection{Choice of the good cells}

The second result is the selection of $X$ and $G$. It concerns only the
structure $\cS$. There are no degrees $k_i$ in it.

\begin{theorem}[{\cite[Section~4.1]{V}}]\label[theorem]{thm:selection}
Let $n$ be sufficiently large. There are a set $X\subset V$, a set $G\subset\cS$ of cells without
letters in $X$, and a finite set $\Lambda\subset\T^V$ of phases
such that (a) and (b) of \cref{thm:analysis} and the following properties hold.
\begin{enumerate}
\item[(f)] $|\Lambda|\le2\ell$. If $\Lambda=\varnothing$ then
$X=\varnothing$ and $G=\cS$.
\item[(g)] For $\lambda\in\Lambda$ and $e\in\cA$ there is a real number
$\delta_e(\lambda)\equiv\lambda_e\pmod{2\pi}$ with
$|\delta_e(\lambda)|\le\ell^{-8}$.
\item[(h)] For $x\in\R^\Lambda$ put $\delta_e(x)=\sum_\lambda x_\lambda\delta_e(\lambda)$
for $e\in\cA$, and
\[
 \norm x_X=\min_{b\in\R^V}\sum_{e\in\cA}|\delta_e(x)-b_e|
 +n^{-20}\max_\lambda|x_\lambda| .
\]
For a cell $f$ without letters in $X$ put $\Psi_f(x)=\sum_{e\in\cA}\Phi_f(e)\delta_e(x)$.
Then for all $f,f'\in G$ and $x\in\R^\Lambda$
\begin{equation}\label{eq:G}
 |\Psi_f(x)-\Psi_{f'}(x)|\le4|\Lambda|\,\ell^{-20}\norm x_X .
\end{equation}
\item[(i)] If $E_X(\theta)\le T$, then there are
$x\in\{-1,0,1\}^\Lambda$, a gauge $\gamma$ and real numbers $\xi_v$ such
that
\begin{equation}\label{eq:decomposition}
 \theta=\gamma+\sum_\lambda x_\lambda\lambda+\xi\ \text{ in }\T^V,\qquad
 \sum_v\xi_v^2\le\frac{\ell^{64}}n .
\end{equation}
\end{enumerate}
\end{theorem}

Here (g) is property (I2) of~\cite[Section~4.1]{V}, and \eqref{eq:G} and
\eqref{eq:decomposition} are the displays (4.4) and (4.5) there. The
construction is as follows. One starts with $X=\varnothing$ and $\Lambda=\varnothing$. As long as there is
a phase with $E_X(\theta)\le T$ that is not close to a sum $\sum x_\lambda\lambda$ with
$x\in\{-1,0,1\}^\Lambda$, one adds it to $\Lambda$, and adds the letters of its
cells with $\norm{\theta_e}>\ell^{-8}$ to $X$. Otherwise one computes for each $f$
how much the sums $\Psi_f$ can deviate from their typical values, and adds to $X$ the
letters that lie in more than $\zeta n$ cells with a large deviation. A
packing argument bounds $|\Lambda|$, and a volume argument shows that the procedure
stops. The set $G$ consists of the cells without letters in $X$ that do not have a
large deviation at the end.

\subsection{Divisibility and transfer}

From now on, $X$, $G$, $\Lambda$ are as in \cref{thm:selection}. For each $\lambda\in\Lambda$ choose a
real number $\sigma(\lambda)\equiv\sum_v\lambda_v\pmod{2\pi}$, and extend $\sigma$ to a
linear form on $\R^\Lambda$. If $\Lambda\neq\varnothing$, fix a cell $f_*\in G$. If $x\in\Z^\Lambda$, the numbers $\delta_e(x)$
represent the phase $\sum_\lambda x_\lambda\lambda$ on the active cells, and
$\Phi_f=0$ on $R(X)$ for $f\in G$. By \eqref{eq:wsum},
\begin{equation}\label{eq:cong}
 \Psi_f(x)\equiv w\sigma(x)\pmod{2\pi}\qquad(f\in G,\ x\in\Z^\Lambda).
\end{equation}
So the linear form
\begin{equation}\label{eq:u}
 u(x)=\frac{\Psi_{f_*}(x)-w\sigma(x)}{2\pi}
\end{equation}
is integer-valued on $\Z^\Lambda$.

\begin{lemma}[{\cite[Lemma~4.2]{V}}]\label[lemma]{lem:divisible}
Suppose that $w\nmid k$ for some admissible $k$. If $x\in\Z^\Lambda$ and
$\norm x_X<K_*$, then $u(x)\in w\Z$.
\end{lemma}

The hypothesis means that $\cS$ is a Latin square of odd order or a Steiner
triple system of order $n\equiv3\pmod6$. The lemma rests on an arithmetic
statement about such structures, \cite[Lemma~3.1]{V}.

\begin{lemma}[{\cite[Lemma~4.3]{V}}]\label[lemma]{lem:transfer}
Let $D=|\Lambda|\ge1$. Let $u_0$ be a linear form on $\R^\Lambda$ such that $\norm x_X\ge K_*$
whenever $x\in\Z^\Lambda$ and $u_0(x)\notin\Z$. Then there is a linear
form $u_1$ on $\R^\Lambda$ such that $u_1-u_0$ is integer-valued on
$\Z^\Lambda$ and
\[
 |u_1(x)|\le\frac{D(6D^2+1)}{2K_*}\norm x_X\qquad(x\in\R^\Lambda).
\]
\end{lemma}

This follows from the transference theorem of
H{\aa}stad~\cite{Hastad}. Neither lemma involves the degrees
$k_i$. Note that $u_0$ may be any real linear form. This will be important.

\section{The balanced weight and the probabilities}\label{sec:prob}

\subsection{The mean weight}

Let
\[
 M=\frac\rho{w|G|}\sum_{f\in G}\Phi_f .
\]
By \cref{lem:weight}, all star sums of $M$ are equal to $\rho$, and
$M=0$ on $R(X)$. For $v\in V$ let $g_v$ be the number of cells of $G$ containing
$v$. The definition of $\Phi_f$ gives
\[
 M_e=\frac\rho{w|G|}\Big(\sum_{v\in e}g_v-q\,\bOne_G(e)\Big).
\]
If $v\in X$ then $g_v=0$. If $v\notin X$, then by (a) at most
$|X|+\zeta n\le2\zeta n$ cells containing $v$ are not in $G$, so
$g_v=\rho+O(\zeta n)$. Also $|G|=|\cS|(1+O(\zeta))=\frac{\rho|V|}3(1+O(\zeta))$, and
$\frac{\rho^2}{w|\cS|}=\frac{3\rho}{w|V|}=\frac12+O(\frac1n)$ for both structures. Hence
\begin{equation}\label{eq:mean}
 M_e=1+O(\zeta)\ \text{ if }e\in G,\qquad
 \tfrac12-C\zeta\le M_e\le\tfrac32+C\zeta\ \text{ if }e\in\cA\setminus G,
\end{equation}
because $M_e=\frac j2+O(\zeta)$ for an active cell $e\notin G$ with $j\in\{1,2,3\}$ letters
outside $X$. In particular $M\ge0$.

\subsection{The balanced weight}

\begin{proposition}\label[proposition]{prop:balanced}
Let $n$ be sufficiently large and $\Lambda\ne\varnothing$. There is a function $Q:\cS\to\R$ with the following
properties.
\begin{enumerate}
\item[(i)] $Q=0$ on $R(X)$. If $e\in\cA$ then $0\le Q_e\le1+\zeta$. If $e\in G$
then $|Q_e-1|\le\zeta$.
\item[(ii)] All star sums of $Q$ are equal to $\rho$.
\item[(iii)] If $x\in\Z^\Lambda$ and $\norm x_X<K_*$, then
$\sum_{e\in\cA}Q_e\delta_e(x)=\sum_{e\in\cA}M_e\delta_e(x)$.
\end{enumerate}
\end{proposition}

The weight $M$ has the properties (ii) and (iii), but its values go up to $\frac32$. The weight $Q$ has
no lower bound outside $G$ except $0$. \Cref{sec:duality,sec:potentials,sec:steiner,sec:latin} are devoted
to the proof of this proposition. We first show that it implies \cref{thm:main}.

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.2} from \texorpdfstring{\cref{prop:balanced}}{Proposition 4.1}}\label{sec:proofmain}

Let $k_1,\dots,k_m$ be as in \cref{thm:main}, in any order, and $\kappa_i=k_i/\rho\ge\alpha$. So
$\alpha\leq\frac1m\le\frac12$.

\emph{Upper bound for the number.} A $k_i$-plex has
$k_i|V|/3=\kappa_iN$ cells. So there are at most
$N!/\prod_i(\kappa_iN)!\le\exp(\Ent(\kappa_1,\dots,\kappa_m)N)$ ordered partitions.

\emph{Lower bound.} We construct $p^1,\dots,p^m$ satisfying the hypotheses of
\cref{thm:analysis} with $X$ and $G$ from \cref{thm:selection}. Then \eqref{eq:lower} gives
the existence and the lower bound, since $n^2/(\log n)^3=o(N)$.

\emph{The case $\Lambda=\varnothing$.} Here $X=\varnothing$ and
$G=\cS$. Put $p^i_e=\kappa_i$ for all $e$ and $i$. Then (c) and (d) are clear. In (e), by \eqref{eq:decomposition} we have
$\theta=\gamma+\xi$ with $|\xi_e|\le3\ell^{32}n^{-1/2}<\pi$, so $\delta_e=\xi_e$.
By \eqref{eq:pair} and \eqref{eq:gaugesum}, $\sum_e\kappa_i\xi_e=k_i\sum_v\xi_v\equiv k_i\sum_v\theta_v$.

\emph{The case $\Lambda\neq\varnothing$.} Let $D=|\Lambda|$, so $1\le D\le2\ell$. Let
$Q$ be as in \cref{prop:balanced}. We
fix a colour $i<m$ and write $k=k_i$, $\kappa=\kappa_i$. We look for $p=p^i$ of the form
\begin{equation}\label{eq:form}
 p=\kappa\big((1-\alpha)Q+\alpha M\big)+\zeta W,
\end{equation}
where $W:\cS\to[-1,1]$ vanishes on $R(X)$ and has star sums $0$. Let $\cW$ be
the set of these functions $W$. In the rest of this section, sums that
contain $\delta_e(x)$ run over $e\in\cA$. For $x\in\R^\Lambda$ put
\[
 \mathsf M(x)=\sum_eM_e\delta_e(x)=\frac\rho{w|G|}\sum_{f\in G}\Psi_f(x),\qquad
 \mathsf E(x)=\kappa(1-\alpha)\sum_e(M_e-Q_e)\delta_e(x).
\]
Then $\sum_e\kappa((1-\alpha)Q_e+\alpha M_e)\delta_e(x)=\kappa\mathsf M(x)-\mathsf E(x)$.

\emph{Step 1. An integral weight.} Write $k=wk_0+k'$ with integers $k_0\ge0$ and
$0\le k'<w$. The set of $y\in\R^G$ with $y_f\ge0$,
$\sum_fy_f=\frac kw$ and $\sum_fy_f\Psi_f(\lambda)=\kappa\mathsf M(\lambda)$ for all $\lambda\in\Lambda$
is a compact polytope. It is not empty, since it contains the point with all
$y_f=\frac k{w|G|}$. Let $y$ be a vertex. It has at most $D+1$ nonzero
coordinates. Let $\lfloor y_f\rfloor$ and $\{y_f\}$ be the integer
and fractional parts. Then $\sum_f\{y_f\}=h+\frac{k'}w$ with an integer $h\ge0$. The function
\[
 g=\sum_{f\in G}\lfloor y_f\rfloor\Phi_f+h\,\Phi_{f_*}
\]
has integer values, vanishes on $R(X)$, and its star sums are
$w(\sum_f\lfloor y_f\rfloor+h)=wk_0=k-k'$. Let
\[
 F(x)=\sum_eg_e\delta_e(x)+\frac{k'}w\Psi_{f_*}(x)-\kappa\mathsf M(x)
 =\sum_{f\in G}\{y_f\}\big(\Psi_{f_*}(x)-\Psi_f(x)\big).
\]
By \eqref{eq:G}, $|F(x)|\le(D+1)\,4D\ell^{-20}\norm x_X\le\frac\zeta2\norm x_X$.

\emph{Step 2. Correction of the phases.} Consider the linear form
\[
 u_0=-\frac{k'}wu+\frac1{2\pi}\mathsf E ,
\]
with $u$ as in \eqref{eq:u}. Let $x\in\Z^\Lambda$ with $\norm x_X<K_*$. By
\cref{prop:balanced}(iii), $\mathsf E(x)=0$. If $k'\neq0$ then \cref{lem:divisible} applies, and
$u(x)\in w\Z$. So $u_0(x)\in\Z$ in all cases, and $u_0$ satisfies the hypothesis of
\cref{lem:transfer}. Let $u_1$ be as in that lemma and $U=2\pi u_1$. Then
\begin{equation}\label{eq:U}
 U(x)\equiv-2\pi\frac{k'}wu(x)+\mathsf E(x)\pmod{2\pi}\quad(x\in\Z^\Lambda),\qquad
 |U(x)|\le\frac\zeta2\norm x_X\quad(x\in\R^\Lambda),
\end{equation}
because $D\le2\ell$ and $K_*=\ell^{10}$.

\emph{Step 3. Choice of $W$.} By the duality between the $\ell^1$ and
$\ell^\infty$ norms,
\[
 \min_{b\in\R^V}\sum_e|\delta_e(x)-b_e|=\max_{W\in\cW}\sum_eW_e\delta_e(x).
\]
Hence $\zeta\norm\cdot_X$ is the support function of the compact convex set of the linear forms
$x\mapsto\zeta\sum_eW_e\delta_e(x)+\zeta n^{-20}\sum_\lambda z_\lambda x_\lambda$
with $W\in\cW$ and $\sum_\lambda|z_\lambda|\le1$. A linear form bounded
by the support function of such a set belongs to the set. We apply this to $F+U$. So there is $W\in\cW$ with
\begin{equation}\label{eq:W}
 \zeta\sum_eW_e\delta_e(x)=F(x)+U(x)+O\big(n^{-20}\max_\lambda|x_\lambda|\big)\qquad(x\in\R^\Lambda).
\end{equation}
We define $p=p^i$ by \eqref{eq:form} with this $W$.

\emph{Step 4. Property \textup{(e)}.} Let $x\in\{-1,0,1\}^\Lambda$. By \eqref{eq:W}, the
definition of $F$ and \eqref{eq:U}, modulo $2\pi$,
\begin{align*}
 \sum_ep_e\delta_e(x)&=\kappa\mathsf M(x)-\mathsf E(x)+F(x)+U(x)+O(n^{-20})\\
 &\equiv\sum_eg_e\delta_e(x)+\frac{k'}w\big(\Psi_{f_*}(x)-2\pi u(x)\big)+O(n^{-20}).
\end{align*}
The bracket is $w\sigma(x)$. Since $g$ is integral, vanishes on $R(X)$ and has
star sums $k-k'$, the first sum is congruent to $(k-k')\sigma(x)$. Therefore
\begin{equation}\label{eq:phase}
 \sum_ep_e\delta_e(x)\equiv k\sigma(x)+O(n^{-20})\pmod{2\pi}.
\end{equation}
Now let $E_X(\theta)\le T$, and write $\theta=\gamma+\sum_\lambda x_\lambda\lambda+\xi$ as in
\eqref{eq:decomposition}. For active $e$ the number $\delta_e(x)+\xi_e$ represents
$\theta_e$, and its absolute value is at most
$D\ell^{-8}+3\ell^{32}n^{-1/2}<\pi$. So $\delta_e=\delta_e(x)+\xi_e$ in (e). Since $p$ has star
sums $k$ and vanishes on $R(X)$, \eqref{eq:pair} gives $\sum_ep_e\xi_e=k\sum_v\xi_v$. With \eqref{eq:phase} and
\eqref{eq:gaugesum},
\[
 \sum_ep_e\delta_e\equiv k\sigma(x)+k\sum_v\xi_v+O(n^{-20})\equiv k\sum_v\theta_v+O(n^{-20}).
\]

\emph{Step 5. Properties \textup{(c)} and \textup{(d)}.} We have defined $p^1,\dots,p^{m-1}$. Let
$p^m=1-\sum_{i<m}p^i$. The star sums of $p^i$ are $\kappa_i\rho=k_i$ for $i<m$, and hence those of
$p^m$ are $\rho-\sum_{i<m}k_i=k_m$. On $R(X)$ we have $p^i=0$ for $i<m$ and $p^m=1$. On $G$, by
\eqref{eq:mean} and \cref{prop:balanced}(i), $p^i=\kappa_i+O(\zeta)$ for $i<m$, and so also for $i=m$.
Let $e$ be active. By \eqref{eq:mean} and $Q_e\ge0$, for $i<m$,
\[
 p^i_e\ge\kappa_i\alpha\big(\tfrac12-C\zeta\big)-\zeta\ge\frac{\alpha^2}3 .
\]
Moreover $\sum_{i<m}\kappa_i=1-\kappa_m\le1-\alpha$, so
\begin{align*}
 \sum_{i<m}p^i_e&\le(1-\alpha)\Big((1-\alpha)(1+\zeta)+\alpha\big(\tfrac32+C\zeta\big)\Big)+m\zeta\\
 &\le(1-\alpha)\Big(1+\frac\alpha2\Big)+C\zeta\le1-\frac\alpha2 .
\end{align*}
Thus $p^m_e\ge\frac\alpha2$. All $p^i_e$ are positive and have sum $1$, so (d) holds with $c_0=\frac{\alpha^2}3$ and
$C_0$ depending only on $\alpha$ and $m$. This completes the
proof of \cref{thm:main}, given \cref{prop:balanced}.\qed

\section{Reduction to one integral relation}\label{sec:duality}

From here to the end of \cref{sec:latin} we prove \cref{prop:balanced}. Let $\Lambda\neq\varnothing$.

\subsection{Separation}

Let $\cB$ be the set of $Q\in\R^{\cA}$ with $0\le Q_e\le1+\zeta$ for $e\in\cA$ and
$|Q_e-1|\le\zeta$ for $e\in G$. Let $\cR$ be the set of $x\in\Z^\Lambda$
with $\norm x_X<K_*$. It is finite, since $\norm\cdot_X$ is a norm. Let $\cU\subset\R^{\cA}$ be the space of the vectors
\[
 \big(\delta_e(x)-b_e\big)_{e\in\cA},\qquad x\in\operatorname{span}_\R\cR,\ b\in\R^V .
\]
Suppose that $Q\in\cB$ satisfies
\begin{equation}\label{eq:moments}
 \sum_{e\in\cA}Q_eu_e=\sum_{e\in\cA}M_eu_e\qquad(u\in\cU).
\end{equation}
Extend $Q$ by $0$ to $R(X)$. Taking $x=0$ and for $b$ the indicator vectors of the letters, we see that $Q$
and $M$ have the same star sums. So $Q$ has all the properties of \cref{prop:balanced}. For $u\in\R^{\cA}$ let
\begin{align*}
 Y(u)&=\sum_{e\in G}|u_e|+\sum_{e\in\cA\setminus G}u_e^+,\\
 L(u)&=\sum_{e\in\cA}M_eu_e-\sum_{e\in G}u_e-\sum_{e\in\cA\setminus G}u_e^+ .
\end{align*}
Clearly
\[
 \max_{Q\in\cB}\sum_{e\in\cA}Q_eu_e=\sum_{e\in G}u_e+\sum_{e\in\cA\setminus G}u_e^++\zeta Y(u).
\]
The restrictions of the forms $u\mapsto\sum Q_eu_e$, $Q\in\cB$, to $\cU$ form a compact
convex subset of the dual space of $\cU$. If the restriction of $u\mapsto\sum M_eu_e$ is not in this set, it can
be separated from it. So if no $Q\in\cB$ satisfies \eqref{eq:moments}, then
\begin{equation}\label{eq:violation}
 L(u)>\zeta Y(u)\qquad\text{for some }u\in\cU .
\end{equation}

\subsection{Scaling and rounding}

\begin{lemma}\label[lemma]{lem:round}
Suppose that \eqref{eq:violation} holds. Then there are $x\in\Z^\Lambda$ and $b\in\R^V$ such that
the vector $u=(\delta_e(x)-b_e)_{e\in\cA}$ has the following properties.
\begin{enumerate}
\item[(i)] The numbers $\Psi_f(x)$, $f\in G$, are all equal.
\item[(ii)] $Y(u)\ge9\ell^{14}$ and $\sum_{e\in\cA}|u_e|\le\ell^{15}$.
\item[(iii)] $L(u)>\frac\zeta2Y(u)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $u$ be as in \eqref{eq:violation}. If $Y(u)=0$, then
$u=0$ on $G$ and $u\le0$ on $\cA\setminus G$, so $L(u)=\sum M_eu_e\le0$ because $M\ge0$. This is a
contradiction. So $Y(u)>0$. Both sides of \eqref{eq:violation} are homogeneous. Put
\[
 \eta=\ell K_*=\ell^{11}
\]
and multiply $u$ by a positive number so that $Y(u)=10\eta/\zeta=10\,\ell^{14}$.

Since $L(u)>0$, \eqref{eq:mean} gives
\[
 0<C\zeta\sum_{e\in G}|u_e|+\Big(\frac12+C\zeta\Big)\sum_{e\in\cA\setminus G}u_e^+
 -\Big(\frac12-C\zeta\Big)\sum_{e\in\cA\setminus G}u_e^- .
\]
Hence $\sum_{e\in\cA\setminus G}u_e^-\le2Y(u)$ and $\sum_{e\in\cA}|u_e|\le3Y(u)$.

Let $x^1,\dots,x^p\in\cR$ be a basis of $\operatorname{span}_\R\cR$. Then $p\le|\Lambda|\le2\ell$, and by the definition
of $\cR$ there are $b^i\in\R^V$ with $\sum_{e\in\cA}|\delta_e(x^i)-b^i_e|<K_*$. Write
$u_e=\sum_ic_i\delta_e(x^i)-b_e$ with real $c_i$. Let $c_i'$ be an
integer nearest to $c_i$ and put
\[
 x'=\sum_ic_i'x^i,\qquad b'=b+\sum_i(c_i'-c_i)b^i,\qquad u'_e=\delta_e(x')-b'_e .
\]
Then $u'-u=\sum_i(c'_i-c_i)(\delta(x^i)-b^i)$, so
$\sum_{e\in\cA}|u'_e-u_e|\le\frac p2K_*\le\eta$. By \eqref{eq:mean} the function $L$ changes by at most $2\eta$ and
$Y$ changes by at most $\eta$ when we pass from $u$ to $u'$. So $Y(u')\ge9\eta/\zeta=9\ell^{14}$ and
\[
 L(u')>\zeta Y(u)-2\eta\ge\zeta Y(u')-3\eta\ge\frac\zeta2Y(u').
\]
Also $\sum|u'_e|\le3Y(u)+\eta\le31\ell^{14}\le\ell^{15}$. This proves (ii) and (iii) for $u'$, $x'$, $b'$.

For (i), let $x\in\cR$ and $f,f'\in G$. By \eqref{eq:cong},
$\Psi_f(x)-\Psi_{f'}(x)$ is a multiple of $2\pi$. By \eqref{eq:G} its modulus is at most $8\ell^{-19}K_*<1$. So it is
$0$. Thus $\Psi_f-\Psi_{f'}$ vanishes on $\cR$, and by linearity at $x'$.
\end{proof}

Note that we scaled \emph{up} before rounding. This gives the lower bound for $Y(u)$, which
makes some error terms harmless later.

\subsection{The integers \texorpdfstring{$j_e$}{j\_e}}

\begin{lemma}\label[lemma]{lem:integers}
Let $x$, $b$, $u$ be as in \cref{lem:round}. There are integers $J$ and $j_e$ $(e\in\cS)$, a phase $\varphi$ and a vector
$b'\in\R^V$ with the following properties.
\begin{enumerate}
\item[(J1)] $j_e=0$ for $e\in G$.
\item[(J2)] All star sums of $j$ are equal to $J$.
\item[(J3)] $\sum_{e\in\cS}|j_e|\le nK$.
\item[(J4)] $\varphi_e\equiv\frac{2\pi j_e}q\pmod{2\pi}$ for all $e\in\cS$. If
$\cS$ is a Latin square, then $n\varphi_v$ depends only on the type of $v$.
\item[(J5)] $u_e=\frac{2\pi}q(j_e-b'_e)$ for $e\in\cA$.
\end{enumerate}
\end{lemma}
\begin{proof}
This is the reduction of~\cite[Section~3.1]{V}. Let $\theta=\sum_\lambda x_\lambda\lambda$, and let
$\delta_e=\delta_e(x)$ for $e\in\cA$. For $e\in R(X)$ choose $\delta_e\equiv\theta_e$ with
$|\delta_e-b_e|\le\pi$. Then $\delta_e\equiv\theta_e\pmod{2\pi}$ for all
$e\in\cS$, and $\delta'_e=\delta_e-b_e$ satisfies
\[
 \sum_{e\in\cS}|\delta'_e|\le\ell^{15}+\pi|X|^2\le K .
\]
For $f\in G$ we have $\Psi_f(\delta)=\Psi_f(x)$, since $\Phi_f=0$ on
$R(X)$. Let $P$ be the common value of these numbers. By \eqref{eq:wsum},
\[
 j_f=\frac{P-\Psi_f(\delta)}{2\pi}
\]
is an integer for every $f\in\cS$. Clearly (J1) holds.

By \eqref{eq:pair}, $\Psi_f(\delta)=w\sum_vb_v+\Psi_f(\delta')$, and by \cref{lem:weight},
$\sum_f|\Psi_f(\delta')|\le4nK$. As $|G|>8nK$, some $f\in G$ has $|\Psi_f(\delta')|<\frac12$. So
$|P-w\sum_vb_v|<\frac12$. If $j_f\ne0$, then
$|\Psi_f(\delta')|\ge2\pi|j_f|-\frac12\ge4|j_f|$. Summing over $f$ gives (J3).

Let $\Delta=\sum_e\delta_e$ and $\Delta_v=\sum_{e\ni v}\delta_e$. Since $\Phi_f(e)=\Phi_e(f)$, the sum of
$\Psi_f(\delta)$ over the star of $v$ is $w\Delta$. So the star sums of $j$ are equal to
$J=(\rho P-w\Delta)/2\pi$. This is (J2). Put
\[
 a_v=\frac1q\Big(\Delta_v-\frac P3\Big),\qquad\varphi=\theta-a\in\T^V.
\]
By the definition of $\Phi_e$ we have $\Psi_e(\delta)=\sum_{v\in e}\Delta_v-q\delta_e$. Hence
\begin{equation}\label{eq:delta}
 \delta_e-a_e=\frac{P-\Psi_e(\delta)}q=\frac{2\pi j_e}q\qquad(e\in\cS),
\end{equation}
and the first part of (J4) follows. If $\cS$ is a Latin square and, say, $v\in V_1$, then
$\Delta_v\equiv n\theta_v+\sum_{v'\in V_2\cup V_3}\theta_{v'}$, so
$n\varphi_v\equiv\frac P3-\sum_{v'\in V_2\cup V_3}\theta_{v'}$ does not depend on $v\in V_1$. The other types are
similar. Finally (J5) follows from \eqref{eq:delta} with $b'=\frac q{2\pi}(b-a)$.
\end{proof}

Let $j$, $J$, $b'$ be as in the lemma and write $b$ for $b'$. Put
\[
 z_e=j_e-b_e\qquad(e\in\cA).
\]
Then $u=\frac{2\pi}qz$ on $\cA$. For $f\in G$ we have $\sum_e\Phi_f(e)j_e=3J-qj_f=3J$ by (J2) and (J1). So
$\sum_{e\in\cA}M_ej_e=\frac{3\rho}wJ$. With \eqref{eq:pair} we get, as $j=0$ on $G$,
\begin{align}
 L(z)&=\frac{3\rho}wJ-\rho\sum_vb_v+\sum_{e\in G}b_e-\sum_{e\in\cA\setminus G}z_e^+,\label{eq:L}\\
 Y(z)&=\sum_{e\in G}|b_e|+\sum_{e\in\cA\setminus G}z_e^+ .\label{eq:Y}
\end{align}
By \cref{lem:round}(ii), $Y(z)=\frac q{2\pi}Y(u)\ge n$. By \cref{lem:round}(iii), $L(z)>\frac\zeta2Y(z)$. So
\cref{prop:balanced} follows from the next statement.

\begin{proposition}\label[proposition]{prop:one}
Let $n$ be sufficiently large. Let $j_e$, $J$ and $\varphi$ satisfy \textup{(J1)--(J4)}, let $b\in\R^V$, and let
$z_e=j_e-b_e$ for $e\in\cA$. If $Y(z)\ge n$, then
\[
 L(z)\le\frac\zeta2Y(z),
\]
where $L(z)$ and $Y(z)$ are given by \eqref{eq:L} and \eqref{eq:Y}.
\end{proposition}

We write $L$ and $Y$ for $L(z)$ and $Y(z)$. Subtracting a real gauge from $b$ changes neither the numbers
$b_e$ nor $\sum_vb_v$, so it does not change $L$ and $Y$.

\section{Potentials and nearly additive relations}\label{sec:potentials}

A potential that is small on $G$ comes from small numbers $b_v$, apart from the letters in $X$.

\begin{lemma}\label[lemma]{lem:spread}
Let $b\in\R^V$. There is a real gauge $t$ such that
\[
 \sum_{v\notin X}|b_v-t_v|\le\frac Cn\sum_{e\in G}|b_e| .
\]
\end{lemma}
\begin{proof}
Put $V'=V\setminus X$, $Y_0=\sum_{e\in G}|b_e|$ and $W_0=\sum_{v\in V'}|b_v|$. By (a) each $v\in V'$ lies in
at most $2\zeta n$ cells that are not in $G$.

\emph{Latin squares.} Let $V_i'=V_i\setminus X$ and $B_i=\sum_{v\in V_i'}b_v$. Adding constants $t_i$ with
$t_1+t_2+t_3=0$ to $b$ on the three types changes $B_i$ by $t_i|V'_i|$. So after subtracting a real gauge we may assume
$B_1=B_2=B_3=B$. Let $v\in V_1'$. Each letter of $V_2\cup V_3$ lies in exactly one cell with $v$. Therefore
\[
 nb_v+2B=\sum_{e\in G,\,e\ni v}b_e+r_v,
\]
where $|r_v|$ is at most $2\zeta n|b_v|$ plus the sum of $|b_{v'}|$ over the letters $v'\in V'$ of other types
whose common cell with $v$ is not in $G$. A given $v'$ occurs for at most $2\zeta n$ letters $v$, so
$\sum_{v\in V_1'}|r_v|\le4\zeta nW_0$. Summing over $v$, first with and then without absolute values, we get
\[
 \sum_{v\in V_1'}|nb_v+2B|\le Y_0+4\zeta nW_0,\qquad
 (n+2|V_1'|)\,|B|\le Y_0+4\zeta nW_0 .
\]
Hence $n\sum_{v\in V_1'}|b_v|\le(Y_0+4\zeta nW_0)+2n|B|\le3(Y_0+4\zeta nW_0)$. The same holds for the other types,
and $W_0\le\frac9nY_0+36\zeta W_0$. Since $\zeta\to0$, this gives $W_0\le\frac{10}nY_0$.

\emph{Steiner triple systems.} Let $B=\sum_{v\in V'}b_v$. As each point other than $v$ lies in exactly
one block with $v$, and $q=\rho-1$, we have
$qb_v+B=\sum_{e\in G,\,e\ni v}b_e+r_v$ for $v\in V'$, with $\sum_v|r_v|\le C\zeta nW_0$. So
$\sum_{v\in V'}|qb_v+B|$ and $(q+|V'|)|B|$ are both at most $3Y_0+C\zeta nW_0$, and we conclude as before with $t=0$.
\end{proof}

The next lemma proves \cref{prop:one} when $j$ is a potential up to a small set of cells.

\begin{lemma}\label[lemma]{lem:additive}
Let $j$, $J$, $b$, $z$ be as in \cref{prop:one}. Suppose that there are $\beta\in\R^V$ and a set $\Xi\subset\cA\setminus G$ with
$|\Xi|\le n\ell^{-4}$ such that $j_e=\beta_e$ for all $e\in\cA\setminus\Xi$. Then
$L\le\frac\zeta2Y$.
\end{lemma}
\begin{proof}
For $e\in G$ we have $\beta_e=j_e=0$. By \cref{lem:spread}, after subtracting a real gauge from $\beta$ we have
$\beta_v=0$ for all $v\notin X$.

\emph{The value of $J$.} We claim that $\frac3wJ=\sum_v\beta_v$. There are letters outside $X$, of each type in
the case of a Latin square, that lie in no cell of $\Xi$. Let $v$ be one of them. Its star consists of active cells
outside $\Xi$, so $J=\sum_{e\ni v}\beta_e$. Since $\beta_v=0$, this is the sum of $\beta_{v'}$ over all letters
$v'$ that lie in a common cell with $v$. For a Steiner triple system we get $J=\sum_v\beta_v$, and $w=3$. For a Latin
square it is the sum of $\beta$ over the two other types. Adding the equations for the three types we get
$3J=2\sum_v\beta_v$, and $w=2$.

\emph{The defect.} Let $c=\beta-b$. On $G$ we have $c_e=-b_e$. By \cref{lem:spread} we can subtract a real gauge from $b$
such that
\begin{equation}\label{eq:cspread}
 \sum_{v\notin X}|c_v|\le\frac Cn\sum_{e\in G}|b_e|\le\frac CnY .
\end{equation}
By \eqref{eq:L} and the claim,
\[
 L=\rho\sum_vc_v-\sum_{e\in G}c_e-\sum_{e\in\cA\setminus G}z_e^+
 =\sum_{e\in\cA\setminus G}(c_e-z_e^+)+\sum_{e\in R(X)}c_e .
\]
If $e\in\cA\setminus(G\cup\Xi)$ then $z_e=c_e\le z_e^+$. If $e\in\Xi$ we use $c_e-z_e^+\le c_e^+$. So
\[
 L\le\sum_{e\in\Xi\cup R(X)}c_e^+\le\sum_{e\in\Xi\cup R(X)}\ \sum_{v\in e}c_v^+ .
\]

\emph{The letters in $X$.} Let $v\in X$. At least $\rho-|X|-|\Xi|\ge\frac\rho2$ cells $e\ni v$ are not in $\Xi$
and have their two other letters $v',v''$ outside $X$. Such a cell lies in $\cA\setminus(G\cup\Xi)$, so $c_e=z_e$ and
$c_v^+\le z_e^++|c_{v'}|+|c_{v''}|$. We sum over these cells and over $v\in X$. Each such cell has only one letter in $X$, and each
$v'\notin X$ occurs at most once for each $v\in X$. Thus
\[
 \frac\rho2\sum_{v\in X}c_v^+\le Y+|X|\sum_{v'\notin X}|c_{v'}|\le\Big(1+\frac{C|X|}n\Big)Y\le2Y .
\]
Together with \eqref{eq:cspread}, $\sum_{v\in V}c_v^+\le\frac CnY$.

\emph{Conclusion.} A letter lies in at most $|\Xi|+|X|\le n\ell^{-4}+\ell^{30}$ cells of
$\Xi\cup R(X)$. So $L\le(n\ell^{-4}+\ell^{30})\frac CnY\le2C\ell^{-4}Y\le\frac\zeta2Y$.
\end{proof}

\section{Steiner triple systems}\label{sec:steiner}

In this section we prove \cref{prop:one} for Steiner triple systems. The next lemma holds for all orders. It says that the phase
$\varphi$ is nearly an $18$-th root of unity at \emph{every} point.

\begin{lemma}\label[lemma]{lem:eighteen}
Let $j$ and $\varphi$ satisfy \textup{(J3)} and \textup{(J4)} in a Steiner triple system of large order $n$. Then for every point
$v$ there are $A_v\in\Z$ and $\xi_v\in\R$ with
\[
 \varphi_v\equiv\frac{2\pi A_v}{18}+\xi_v\pmod{2\pi},\qquad|\xi_v|\le\frac1{100}.
\]
\end{lemma}
\begin{proof}
Let $\mathrm z_v=e^{\ii\varphi_v}$ and $S_t=\sum_v\mathrm z_v^t$ for $t=1,2,3$. For a point $v$ let $|j|_v=\sum_{e\ni v}|j_e|$.
For a block $\{v,v',v''\}=e$ we have
$\mathrm z_v^t\mathrm z_{v'}^t-\overline{\mathrm z_{v''}^t}=\overline{\mathrm z_{v''}^t}(e^{\ii t\varphi_e}-1)$. The map $v'\mapsto v''$
is a permutation of the points other than $v$. Summing over all $v'\ne v$ and using (J4),
\begin{equation}\label{eq:reflection}
 \big|\mathrm z_v^t(S_t-\mathrm z_v^t)-\overline{(S_t-\mathrm z_v^t)}\big|\le2\sum_{e\ni v}\frac{2\pi t|j_e|}q\le\frac{C|j|_v}n .
\end{equation}
By (J3), $|j|_v\le nK$ for each $v$, and $\sum_v|j|_v\le3nK$.

\emph{One of the sums is large.} We show that $|S_t|\ge\frac n{10}$ for some $t\in\{1,2,3\}$. Suppose that
$|S_1|,|S_2|<\frac n{10}$. For $t=1$, \eqref{eq:reflection} reads
$\mathrm z_vS_1-\mathrm z_v^2-\overline{S_1}+\overline{\mathrm z_v}=\eps_v$ with $\sum_v|\eps_v|\le CK$. Summing over $v$ gives
\[
 S_1^2-n\overline{S_1}=S_2-\overline{S_1}+O(K),
\]
so $\frac9{10}n|S_1|\le|S_2|+|S_1|+O(K)\le\frac n5+O(K)$ and $|S_1|\le1$ for large $n$. Multiplying by $\mathrm z_v$ first and then summing gives
\[
 S_1S_2-S_3-|S_1|^2+n=O(K).
\]
Hence $|S_3|\ge n-\frac n{10}-1-O(K)\ge\frac n{10}$.

\emph{Conclusion.} Let $|S_t|\ge\frac n{10}$ and $\omega=\overline{S_t}/S_t$, so $|\omega|=1$. By \eqref{eq:reflection},
$|\mathrm z_v^tS_t-\overline{S_t}|\le CK$ for \emph{all} $v$, so $\mathrm z_v^t=\omega+O(\frac Kn)$. Summing over $v$,
$S_t=n\omega+O(K)$. We insert this in $\omega S_t=\overline{S_t}$ and get $\omega^2=\overline\omega+O(\frac Kn)$, that
is, $\omega^3=1+O(\frac Kn)$. So $\mathrm z_v^{3t}=1+O(\frac Kn)$ for all $v$. Since $3t$ divides $18$, we have
$\mathrm z_v^{18}=1+O(\frac Kn)$, and the lemma follows.
\end{proof}

\begin{proof}[Proof of \cref{prop:one} for Steiner triple systems]
Let $\Xi$ be the set of active blocks with $|j_e|>\frac q{100}$. By (J1) and (J3), $\Xi\cap G=\varnothing$ and
$|\Xi|\le100nK/q\le n\ell^{-4}$. Let $e\in\cA\setminus\Xi$. By (J4) and \cref{lem:eighteen},
\[
 \frac{2\pi}{18}\sum_{v\in e}A_v\equiv\frac{2\pi j_e}q-\xi_e\pmod{2\pi}.
\]
The right side has modulus at most $\frac{2\pi}{100}+\frac3{100}<\frac{2\pi}{18}$. So $18$ divides $\sum_{v\in e}A_v$, and
the right side is a multiple of $2\pi$ of modulus less than $2\pi$. Hence $\frac{2\pi j_e}q=\xi_e$ as real numbers. So
$j_e=\beta_e$ for all $e\in\cA\setminus\Xi$, with $\beta_v=\frac q{2\pi}\xi_v$. Apply \cref{lem:additive}.
\end{proof}

\section{Latin squares}\label{sec:latin}

In this section we prove \cref{prop:one} for Latin squares. So $\rho=q=n$ and $w=2$.

\subsection{Labels}

Let $j$, $J$, $\varphi$ satisfy (J1)--(J4). By (J4) there are $\beta_1,\beta_2,\beta_3\in\T$ and $\psi_v\in\Z_n$ with
$\varphi_v=\beta_i+\frac{2\pi}n\psi_v$ for $v\in V_i$. The sum $\beta_1+\beta_2+\beta_3$ is a multiple of $\frac{2\pi}n$, since
$n\varphi_e=0$. Changing $\beta_3$ and all $\psi_v$ with $v\in V_3$, we may assume that it is $0$. Then
\begin{equation}\label{eq:labels}
 \psi_{v_1}+\psi_{v_2}+\psi_{v_3}\equiv j_e\pmod n\qquad\text{for every cell }e=\{v_1,v_2,v_3\}.
\end{equation}
We call $\psi_v$ the \emph{label} of $v$. For $t\in\Z_n$ let $m_i(t)$ be the number of letters of type $i$ with label
$t$. For a letter $v$ let $|j|_v=\sum_{e\ni v}|j_e|$. By (J3), $\sum_{v\in V_i}|j|_v\le nK$ for each type. By (J2), $nJ=\sum_ej_e$, and so $|J|\le K$. Let
\[
 \mu_1=K\ell^5 .
\]

\subsection{Labels that are repeated often}\label{sec:often}

Suppose that $\mu=\max_{i,t}m_i(t)\ge\mu_1$. We show that $j$ is a potential outside a small set.

Let $T_1=100K$ and call a letter $v$ \emph{light} if $|j|_v\le T_1$. At most $\frac n{100}$ letters of each type are not light. Let
$\{a,b,c\}=\{1,2,3\}$ and let $v\in V_c$ be light. At most $T_1$ cells $e\ni v$ have $j_e\neq0$. In the other cells
a letter of type $a$ with label $t$ is joined with a letter of type $b$ with label $-\psi_v-t$. So
\begin{equation}\label{eq:reflect}
 |m_a(t)-m_b(-\psi_v-t)|\le T_1\qquad(t\in\Z_n).
\end{equation}
Let $\bar v\in V_c$ also be light and $d=\psi_v-\psi_{\bar v}$. We apply \eqref{eq:reflect} to $v$ at $t$ and to $\bar v$ at $t+d$, and
get
\begin{equation}\label{eq:shift}
 m_a(t+d)\ge m_a(t)-2T_1 .
\end{equation}

For each type $i$ let $A_i\subset\Z_n$ be the set of labels of the light letters of type $i$, and $D_i=A_i-A_i$. Since each label
occurs at most $\mu$ times, $|A_i|\ge\frac{0.99n}\mu$. By the choice of $\mu$ and \eqref{eq:reflect}, each type $a$ has a label $x_a$ with
$m_a(x_a)\ge\mu-T_1$. By \eqref{eq:shift}, applied twice,
\[
 m_a(x_a+d+d')\ge\mu-5T_1\ge0.99\mu\qquad(d\in D_b,\ d'\in D_c).
\]
Here we used $\mu\ge\mu_1\ge500T_1$. So $|D_b+D_c|\le\frac n{0.99\mu}\le1.03\,|A_b|$.

\emph{$D_b$ is a subgroup.} Let $d=x-y$ with $x,y\in A_b$. The sets $x-A_b$ and $y-A_b$ lie in $D_b$, which has fewer than
$\frac32|A_b|$ elements. So they have more than $\frac12|A_b|$ elements in common. This means that more than half of the elements $s$ of $A_b$
satisfy $s-d\in A_b$. If $d'\in D_b$ is a second difference, there is $s\in A_b$ with
$s-d\in A_b$ and $s-d'\in A_b$. So $d-d'=(s-d')-(s-d)\in D_b$.

\emph{One subgroup for all types.} The subgroup $D_b+D_c$ contains $D_b$ and has at most $1.03|A_b|\le1.03|D_b|$ elements. So
$D_b+D_c=D_b$. This holds for all pairs of types. Therefore $D_1=D_2=D_3=:H$. Let $\lambda=n/|H|$, so that $H=\lambda\Z_n$ and
\[
 \lambda\ge0.99\mu\ge0.99\,K\ell^5 .
\]

\emph{Integer values of the letters.} The labels of the light letters of type $i$ lie in one coset $\tau_i+H$. At most
$0.03n^2$ cells contain a letter that is not light, and at most $nK$ cells have $j_e\ne0$. So some cell has three light
letters and $j_e=0$, and $\tau_1+\tau_2+\tau_3\in H$ by \eqref{eq:labels}. We may choose $\tau_3$ such that
$\tau_1+\tau_2+\tau_3=0$. We replace $\psi_v$ by $\psi_v-\tau_i$ for $v\in V_i$. Then \eqref{eq:labels} still holds, and
$\psi_v\in H$ for all light $v$.

For each letter $v$ let $r_v$ be an integer of smallest modulus with $r_v\equiv\psi_v\pmod\lambda$. This makes sense because $\lambda\mid n$. If
$e\ni v$ and the other two letters of $e$ are light, then $j_e\equiv r_v\pmod\lambda$, and so $|j_e|\ge|r_v|$. There are at least
$0.98n$ such cells. By (J3), $0.98n|r_v|\le nK$ and hence $|r_v|\le2K$.

Let $\Xi=\{e\in\cA:|j_e|\ge\frac\lambda2\}$. Then $\Xi\cap G=\varnothing$ and
\[
 |\Xi|\le\frac{2nK}\lambda\le3n\ell^{-5}\le n\ell^{-4}.
\]
If $e\in\cA\setminus\Xi$, then $r_e\equiv j_e\pmod\lambda$ and $|j_e-r_e|<\frac\lambda2+6K<\lambda$. So $j_e=r_e$.
\Cref{lem:additive} with $\beta=r$ gives $L\le\frac\zeta2Y$, as required.

\subsection{Crossings}\label{sec:crossings}

From now on we assume that
\begin{equation}\label{eq:rare}
 m_i(t)<\mu_1=K\ell^5\qquad\text{for all $i$ and $t$.}
\end{equation}
Place the elements of $\Z_n$ on a circle. The \emph{cut} $s\in\Z_n$ is the gap between $s-1$ and $s$.
Let $e$ be a cell, $v$ its letter of type $i$ and $p=\psi_v$. We move a point from $p$ to $p-j_e$ in
$|j_e|$ unit steps. The $k$-th step, $0\le k<|j_e|$, crosses the cut
\[
 p_i(e,k)=\begin{cases}p-k&\text{if }j_e>0,\\p+1+k&\text{if }j_e<0.\end{cases}
\]
If $|j_e|>n$ the same cut is crossed several times. Let $x$ be the letter of type $c$ of $e$, and let $a,b$ be the other types. By
\eqref{eq:labels},
\begin{equation}\label{eq:match}
 p_b(e,|j_e|-1-k)=1-\psi_x-p_a(e,k)\qquad(0\le k<|j_e|).
\end{equation}
Indeed, let $p,p'$ be the labels of the letters of types $a$ and $b$, so $p+p'=j_e-\psi_x$. If $j_e>0$, the sum of the two
cuts is $p-k+p'-j_e+1+k$. If $j_e<0$, it is $p+1+k+p'+1+|j_e|-1-k$. Both are equal to $1-\psi_x$.

For a letter $x$ of type $c$ and a type $a\ne c$ let
\[
 h^a_x(s)=\sum_{e\ni x}\sgn(j_e)\,\#\{k:p_a(e,k)=s\}
\]
be the signed number of crossings of $s$ by the cells containing $x$. By \eqref{eq:match},
\begin{equation}\label{eq:hmatch}
 h_x^a(s)=h_x^b(1-\psi_x-s).
\end{equation}

\begin{lemma}\label[lemma]{lem:identity}
For each type $i$ there is a function $F_i:\Z_n\to\R$ such that for all $\{a,b,c\}=\{1,2,3\}$, all letters $x$ of type
$c$ and all $s\in\Z_n$
\[
 h^a_x(s)=\frac Jn-F_a(s)-F_b(1-\psi_x-s).
\]
\end{lemma}
\begin{proof}
Since $\sum_t(m_i(t)-1)=0$, there is a unique function $F_i$ with $F_i(t+1)-F_i(t)=m_i(t)-1$ and $\sum_tF_i(t)=0$. For a single cell
$e$ with label $p$ at type $a$, consider the function $\chi(s)=\sgn(j_e)\#\{k:p_a(e,k)=s\}$. Each unit step shows that
$\chi(s)-\chi(s+1)=\bOne[s=p]-\bOne[s=p-j_e]$. Now sum over the cells $e\ni x$. By \eqref{eq:labels}, $p-j_e=-\psi_x-p'$, where $p'$ is the
label of the letter of type $b$. So
\[
 h_x^a(s)-h_x^a(s+1)=m_a(s)-m_b(-\psi_x-s).
\]
The function $-F_a(s)-F_b(1-\psi_x-s)$ has the same differences. So the two functions differ by a constant.
Summing over $s$, and using $\sum_sh_x^a(s)=\sum_{e\ni x}j_e=J$, we see that the constant is $\frac Jn$.
\end{proof}

\subsection{Ordinary cuts are crossed zero times}

Put
\[
 R=\ell^4,\qquad T_0=\mu_1K^4R^2\ell^{12}.
\]
These are powers of $\ell$. Let $N_i(s)$ be the number of cells $e$ with $p_i(e,k)=s$ for at least one $k$. Call $s$ \emph{charged} at type $i$
if $N_i(s)\ge\frac nR$, and let $S_i$ be the set of these cuts. Since $\sum_sN_i(s)\le\sum_e|j_e|\le nK$,
\begin{equation}\label{eq:charged}
 |S_i|\le KR .
\end{equation}

\begin{lemma}\label[lemma]{lem:zero}
Let $\{a,b,c\}=\{1,2,3\}$, and let $x_0$ be a letter of type $c$ with $|j|_{x_0}\le T_0$. Let $s\notin S_a$ be a cut such that $t=1-\psi_{x_0}-s\notin S_b$. Then
$h^a_{x_0}(s)=0$.
\end{lemma}
\begin{proof}
Consider a letter $y'$ of type $a$ and letters $x,x'$ of type $c$. There are $n^3$ triples $(y',x,x')$. Define
\begin{itemize}
\item $z$ as the letter of type $b$ in the cell containing $y'$ and $x_0$,
\item $z'$ as the letter of type $b$ in the cell containing $y'$ and $x'$,
\item $y$ as the letter of type $a$ in the cell containing $x$ and $z$,
\item $x''$ as the letter of type $c$ in the cell containing $y$ and $z'$.
\end{itemize}
Let $s'=1-\psi_{x'}-t$. We claim that for some triple all the following conditions hold.
\begin{enumerate}
\item[(1)] $j=0$ at the four cells $\{y',x_0,z\}$, $\{y',x',z'\}$, $\{y,x,z\}$ and $\{y,x'',z'\}$.
\item[(2)] $h^a_x(s)=0$.
\item[(3)] $h^a_{x'}(s')=0$.
\item[(4)] $h^a_{x''}(s')=0$.
\end{enumerate}
We count the triples that violate them.

\emph{Condition \textup{(1)}.} At most $T_0$ letters $y'$ have $j\neq0$ at the first cell. When $(y',x')$ varies, the second cell runs once through
all cells. The map $y'\mapsto z$ is bijective, so when $(y',x)$ varies, the third cell runs once through all cells. For fixed $y'$, the map $x\mapsto y$ is a bijection onto $V_a$, and $x'\mapsto z'$ is a bijection onto
$V_b$. So when $(x,x')$ varies, the fourth cell runs once through all cells. By (J3), at most $T_0n^2+3Kn^2$ triples violate (1).

\emph{Condition \textup{(2)}.} If $h^a_x(s)\ne0$, then some cell containing $x$ crosses $s$ at type $a$. The number of these
$x$ is at most $N_a(s)<\frac nR$. So at most $n^3/R$ triples violate (2).

\emph{Condition \textup{(3)}.} By \eqref{eq:hmatch}, $h^a_{x'}(s')=h^b_{x'}(t)$. As $t\notin S_b$, at most
$n^3/R$ triples violate (3).

\emph{Condition \textup{(4)}.} Fix $y'$ and $x'$. Then $z$, $z'$ and $s'$ are fixed, and $x\mapsto y\mapsto x''$ is a
bijection. So at most $N_a(s')$ letters $x$ violate (4). When $x'$ varies, $s'=1-\psi_{x'}-t$ takes each value less than
$\mu_1$ times, by \eqref{eq:rare}. So at most $n\,\mu_1\sum_sN_a(s)\le\mu_1Kn^2$ triples violate (4).

The total is at most $(T_0+3K+\mu_1K)n^2+2n^3/R<n^3$, which proves the claim. Fix a triple with (1)--(4). By (1) and
\eqref{eq:labels},
\[
 \psi_{x''}=-\psi_y-\psi_{z'}=(\psi_x+\psi_z)+(\psi_{y'}+\psi_{x'})=\psi_x+\psi_{x'}-\psi_{x_0}.
\]
Let $t'=1-\psi_x-s$. Then $1-\psi_{x''}-s'=\psi_{x_0}-\psi_x+t=t'$. So by \cref{lem:identity} the conditions (2), (3), (4) say that
\[
 F_a(s)+F_b(t')=F_a(s')+F_b(t)=F_a(s')+F_b(t')=\frac Jn .
\]
The first expression plus the second minus the third is $F_a(s)+F_b(t)=\frac Jn$. By \cref{lem:identity},
$h_{x_0}^a(s)=0$.
\end{proof}

So the numbers $J/n-F_a(s)-F_b(t)$ satisfy a quadrangle condition, and a fourth corner is obtained from three others.

\subsection{Discarding the ordinary crossings}

For a cell $e$ let
\[
 a_i(e)=\#\{k:p_i(e,k)\in S_i\}\quad(i=1,2,3),\qquad
 \hj_e=\sgn(j_e)\min\big(|j_e|,\,a_1(e)+a_2(e)+a_3(e)\big).
\]
Every cut is crossed by $e$ at most $1+\frac{|j_e|}n$ times at each type. So by \eqref{eq:charged}
\begin{equation}\label{eq:asize}
 |\hj_e|\le a_1(e)+a_2(e)+a_3(e)\le3KR\Big(1+\frac{|j_e|}n\Big).
\end{equation}

\begin{lemma}\label[lemma]{lem:total}
We have $\big|\frac32nJ-\sum_{e\in\cS}\hj_e\big|\le n\ell^{-5}$.
\end{lemma}
\begin{proof}
For $\{a,b,c\}=\{1,2,3\}$ and a cell $e$ with letter $x$ of type $c$ let
\[
 \alpha_c(e)=\#\{k:p_a(e,k)\in S_a\text{ or }1-\psi_x-p_a(e,k)\in S_b\}.
\]
By \eqref{eq:match} this is symmetric in $a$ and $b$, and
\begin{equation}\label{eq:alphabounds}
 \max(a_a(e),a_b(e))\le\alpha_c(e)\le a_a(e)+a_b(e).
\end{equation}
For a letter $x$ of type $c$,
\[
 \sum_{e\ni x}\sgn(j_e)\alpha_c(e)=\sum_{s\in S(x)}h_x^a(s),\qquad S(x)=\{s:s\in S_a\text{ or }1-\psi_x-s\in S_b\}.
\]
If $|j|_x\le T_0$, then by \cref{lem:zero} the sum on the right does not change if we extend it to all $s$. So it is $J$.

\emph{Heavy letters.} Suppose $|j|_x>T_0$. We claim that
\begin{equation}\label{eq:sqrt}
 |h_x^a(s)|\le4\sqrt{\mu_1|j|_x}\qquad(s\in\Z_n).
\end{equation}
Let $g$ be the number of pairs $(e,k)$ with $e\ni x$ and $p_a(e,k)=s$. Then $|h_x^a(s)|\le g\le|j|_x$, and
$g\le\sum_{e\ni x}(1+\frac{|j_e|}n)\le n+K\le2n$. Given $k$ and the sign of $j_e$, the cut $s$ determines the label of the letter of type
$a$ in $e$, so there are fewer than $2\mu_1$ pairs for each $k$. If $g<4\mu_1$, then $g^2\le4\mu_1|j|_x$. If $g\ge4\mu_1$, let
$\kappa=\lfloor g/4\mu_1\rfloor$, so that $\frac g{8\mu_1}\le\kappa\le n$. At least $\frac g2$ of the pairs have $k\ge\kappa$. If a cell $e$ occurs in
$r\ge1$ of these pairs, then $|j_e|>\kappa+(r-1)n\ge r\kappa$. Hence $|j|_x\ge\frac g2\kappa\ge\frac{g^2}{16\mu_1}$. This proves
\eqref{eq:sqrt}.

There are at most $nK/T_0$ heavy letters of type $c$, and $|S(x)|\le2KR$. By the Cauchy--Schwarz inequality,
\begin{align*}
 \Big|nJ-\sum_{e}\sgn(j_e)\alpha_c(e)\Big|
 &\le\frac{nK}{T_0}|J|+8KR\sqrt{\mu_1}\sum_{x\text{ heavy}}\sqrt{|j|_x}\\
 &\le\frac{nK^2}{T_0}+8KR\sqrt{\mu_1}\cdot\frac{nK}{\sqrt{T_0}}\le9n\ell^{-6},
\end{align*}
by the choice of $T_0$.

\emph{Cells with two charged types.} We compare $\frac12\sum_c\alpha_c(e)$ with $|\hj_e|$. If at most one of the numbers
$a_i(e)$ is not $0$, say $a_i(e)$, then \eqref{eq:alphabounds} gives $\alpha_c(e)=a_i(e)$ for $c\ne i$ and $\alpha_i(e)=0$, so both quantities
equal $a_i(e)$. In general both lie between $0$ and $a_1(e)+a_2(e)+a_3(e)$. So
\[
 \Big|\sum_e\hj_e-\frac12\sum_{c=1}^3\sum_e\sgn(j_e)\alpha_c(e)\Big|\le\sum_{e\in\mathcal D}\big(a_1(e)+a_2(e)+a_3(e)\big),
\]
where $\mathcal D$ is the set of cells for which at least two of the $a_i(e)$ are positive. Let $h=K^2R\ell^6$. By
\eqref{eq:asize} and (J3), the cells with $|j_e|\ge h$ contribute at most
\[
 3KR\Big(\frac{nK}h+K\Big)\le4n\ell^{-6}.
\]
If $e\in\mathcal D$ and $|j_e|<h$, then for two types the label of the letter of $e$ has distance at most $h$ from a charged
cut. By \eqref{eq:charged} and \eqref{eq:rare} there are at most $(2h+1)KR\mu_1$ such letters of each type, and two letters
determine the cell. So these cells contribute at most $3\big((2h+1)KR\mu_1\big)^2\cdot6KR$, which is a power of $\ell$.

Adding everything, $|\frac32nJ-\sum_e\hj_e|\le\frac32\cdot9n\ell^{-6}+5n\ell^{-6}\le n\ell^{-5}$.
\end{proof}

\subsection{End of the proof}

For a letter $v$ of type $i$ let $\tau_v\ge0$ be the largest integer such that the cuts $\psi_v+1,\dots,\psi_v+\tau_v$ all lie in $S_i$. So
$\tau_v\le|S_i|\le KR$, and the cut $\psi_v+\tau_v+1$ is not charged at type $i$. A cell $e\ni v$ with $j_e<-\tau_v$ crosses this
cut at type $i$. Hence
\begin{equation}\label{eq:fewlong}
 \text{fewer than }\frac nR\text{ cells }e\ni v\text{ have }j_e<-\tau_v .
\end{equation}
By \cref{lem:spread} we may subtract a real gauge from $b$ so that
\begin{equation}\label{eq:bspread}
 \sum_{v\notin X}|b_v|\le\frac CnY .
\end{equation}
Let $u_v=(-b_v-\tau_v)^+$.

\emph{The sum of the $u_v$.} If $v\notin X$ then $u_v\le|b_v|$. Let $v\in X$. By \eqref{eq:fewlong}, at least $n-|X|-\frac nR\ge\frac n2$
cells $e\ni v$ have $j_e\ge-\tau_v$ and their two other letters $v',v''$ outside $X$. They lie in $\cA\setminus G$, and
$z_e=j_e-b_e\ge-\tau_v-b_v-|b_{v'}|-|b_{v''}|$. So
$u_v\le z_e^++|b_{v'}|+|b_{v''}|$. Summing over these cells and over $v\in X$ we get
\[
 \frac n2\sum_{v\in X}u_v\le Y+|X|\sum_{v'\notin X}|b_{v'}|\le2Y .
\]
Together with \eqref{eq:bspread},
\begin{equation}\label{eq:usum}
 \sum_{v\in V}u_v\le\frac CnY .
\end{equation}

\emph{The sum $L$.} By \eqref{eq:L}, \cref{lem:total} and $n\sum_vb_v=\sum_{e\in\cS}b_e$,
\[
 L\le n\ell^{-5}+\sum_{e\in\cS}(\hj_e-b_e)+\sum_{e\in G}b_e-\sum_{e\in\cA\setminus G}z_e^+ .
\]
On $G$ we have $j_e=\hj_e=0$. So
\begin{equation}\label{eq:Lsplit}
 L\le n\ell^{-5}+\sum_{e\in\cA\setminus G}\big((\hj_e-b_e)-(j_e-b_e)^+\big)+\sum_{e\in R(X)}(\hj_e-b_e).
\end{equation}

\emph{Cells in $\cA\setminus G$.} If $j_e\ge0$ or $\hj_e=j_e$, then $\hj_e\le j_e$ and the term is at most $0$. Let $B$ be the set of the
other cells in $\cA\setminus G$. For $e\in B$ we have $j_e<0$ and $a_1(e)+a_2(e)+a_3(e)<|j_e|$. Let $v_i$ be the letter of type $i$ of $e$. If
$|j_e|\le\tau_{v_i}$ for some $i$, then all cuts that $e$ crosses at type $i$ are charged, and $a_i(e)=|j_e|$, a contradiction. So
$|j_e|>\tau_{v_i}$ for all $i$. Then the first $\tau_{v_i}$ cuts crossed at type $i$ are charged, and $a_i(e)\ge\tau_{v_i}$. Hence
$\hj_e\le-\tau_{v_1}-\tau_{v_2}-\tau_{v_3}$ and
\[
 \hj_e-b_e\le\sum_{v\in e}(-b_v-\tau_v)\le\sum_{v\in e}u_v .
\]
By \eqref{eq:fewlong} each letter lies in fewer than $\frac nR$ cells of $B$. So the first sum in \eqref{eq:Lsplit} is at most
$\frac nR\sum_vu_v$.

\emph{Cells in $R(X)$.} Here $-b_v\le u_v+\tau_v\le u_v+KR$. Each letter lies in at most $|X|$ cells of $R(X)$, and $|R(X)|\le|X|^2$. By
\eqref{eq:asize} and (J3), the second sum in \eqref{eq:Lsplit} is at most
\[
 3KR\big(|X|^2+K\big)+3KR|X|^2+|X|\sum_vu_v\le n\ell^{-5}+|X|\sum_vu_v .
\]

\emph{Conclusion.} By \eqref{eq:usum} and the hypothesis $Y\ge n$ of \cref{prop:one},
\[
 L\le2n\ell^{-5}+\Big(\frac nR+|X|\Big)\frac CnY\le\big(2\ell^{-5}+2C\ell^{-4}\big)Y\le\frac\zeta2Y,
\]
since $R=\ell^4$ and $\zeta=\ell^{-3}$. This completes the proof of \cref{prop:one}, and with it the proofs of
\cref{prop:balanced} and \cref{thm:main}.\qed

\section{Remarks and questions}\label{sec:questions}

\emph{Rate.} The proof gives more than the error $o(N)$ in the exponent of \cref{thm:main}. By \eqref{eq:lower} the number of
ordered partitions is at least
\[
 \exp\Big(\Ent\Big(\frac{k_1}\rho,\dots,\frac{k_m}\rho\Big)N-\frac{Cn^2}{(\log n)^3}\Big)
\]
with $C$ depending only on $\alpha$ and $m$, and it is at most the same expression with $C=0$.

\emph{Why the jumps matter.} The structure of $j$ has to be used in \cref{prop:one}. Suppose that there were a relation with
$j_e\ge0$ for all $e$ and $J>0$. Take $b=0$. Then $\sum_ej_e^+=nJ$ in a Latin square, which is less than $\frac32nJ$. No weight with values in
$[0,1+\zeta]$ could then have the same value as $M$ on this relation. \Cref{prop:one} shows that there is no such relation. Indeed, $J$ is a positive
integer. Apply the proposition with $b=0$ to $j$ if $J\ge2$ and to $2j$ if $J=1$. In both cases $Y\ge n$, since a cell with a letter
outside $X$ is active.

\begin{enumerate}
\item \emph{Many parts.} In \cref{thm:main} the number of parts is fixed and each part has positive proportion. What happens if
$m$ grows with $n$?

\item \emph{Odd parts in even order.} Let $n$ be even. Which Latin squares of order $n$ can be partitioned into plexes of prescribed sizes some
of which are odd? For single plexes this is~\cite[Section~8, Question~3]{V}.

\item \emph{Explicit bounds.} Find an explicit order from which every Latin square of order divisible by $8$ splits into four equal
plexes. Is the statement true for every order divisible by $8$? This would follow from
the conjecture of Wanless on disjoint duplexes.
\end{enumerate}

\leansection
\section*{Use of artificial intelligence}

The author directed the project. Claude Opus 5.6 (Anthropic) found the proof given here, wrote the Lean formalization and the
manuscript. Astra 6.3, used through Codex, had earlier found a different proof of the main theorem, which this one replaces. The Lean
development reuses the formalization of~\cite{V}, written by Astra 6.3.
Separate sessions of Claude Opus 5.6 reviewed the arguments and the manuscript, and audited the formal statements.
No human expert has reviewed the proofs.


\begin{thebibliography}{99}

\bibitem{AHMV}
N. Alon, P. Haxell, A. Milojevi\'c and J. Verstra\"ete,
\emph{Spanning subhypergraphs with degree constraints},
\arxiv{2609.13002v2}, 2026.

\bibitem{BM}
C. Bowtell and R. Montgomery, \emph{Almost every Latin square has a
decomposition into transversals}, \arxiv{2501.05438v1}, 2025.

\bibitem{BH}
D. Bryant and D. Horsley, \emph{Steiner triple systems without
parallel classes}, SIAM J. Discrete Math. \textbf{29} (2015),
693--696. \doi{10.1137/140996999}.

\bibitem{CW}
N. J. Cavenagh and I. M. Wanless, \emph{Partitions of Latin squares into
symmetric $2$-plexes}, \arxiv{2612.50637v1}, 2026.

\bibitem{EW}
J. Egan and I. M. Wanless, \emph{Latin squares with no small odd
plexes}, J. Combin. Des. \textbf{16} (2008), 477--492.
\doi{10.1002/jcd.20178}.

\bibitem{EWpart}
J. Egan and I. M. Wanless, \emph{Indivisible partitions of latin
squares}, J. Statist. Plann. Inference \textbf{141} (2011), 402--417.
\doi{10.1016/j.jspi.2010.06.020}.

\bibitem{Hastad}
J. H{\aa}stad, \emph{Dual vectors and lower bounds for the nearest
lattice point problem}, Combinatorica \textbf{8} (1988), 75--81.
\doi{10.1007/BF02122554}.

\bibitem{HZ}
J. Hou and Y. Zhang, \emph{Resolutions of random designs and regular
hypergraphs}, \arxiv{2612.35504v1}, 2026.

\bibitem{Pula}
K. Pula, \emph{A generalization of plexes of Latin squares}, Discrete
Math. \textbf{311} (2011), 577--581.
\doi{10.1016/j.disc.2011.01.007}. Numbering from \arxiv{1008.0176v1}.

\bibitem{V}
E. Vine, \emph{Proper plexes in Latin squares and Steiner triple
systems}, Zenodo, 2027. \doi{10.5281/zenodo.25867516}.

\bibitem{Wanless}
I. M. Wanless, \emph{A generalisation of transversals for Latin
squares}, Electron. J. Combin. \textbf{9} (2002), R12.
\doi{10.37236/1629}.

\end{thebibliography}
\end{document}